\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=22.55cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,needspace}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}

\newcommand{\ind}{\mathbf 1}

\usepackage{esint,bm,mathrsfs}

\newcommand{\E}{\mathbb E}

\title[Riesz Transforms in Ball and Cube BMO]{Riesz Transforms in Ball and Cube BMO}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}
\subjclass[2020]{Primary 42B20. Secondary 42B35}
\keywords{Riesz transforms, mean oscillation, dimension dependence, heat equation}
\hypersetup{pdftitle={Riesz Transforms in Ball and Cube BMO},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}

\begin{document}
\begin{abstract}
For Euclidean balls and for axis-parallel cubes we prove that the $L^\infty$ to $\mathrm{BMO}_p$ norms of a coordinate Riesz transform and of the full Euclidean Riesz vector are comparable to $\sqrt{\log(d+2)}$ for $p=1,2$, with absolute comparison constants.
\end{abstract}
\maketitle\enlargethispage{2pt}

\section{Introduction}
The dimension dependence of the endpoint Riesz estimate depends on how oscillation is measured. We work with normalized Lebesgue averages on geometric sets, as distinct from the semigroup setting of \cite{JM}. For either the family $\mathcal B$ of Euclidean balls or that of axis-parallel cubes put
\[
 \|g\|_{\mathrm{BMO}_p(\mathcal B)}=
 \sup_{B\in\mathcal B}\Big(\fint_B |g-g_B|^p\Big)^{1/p}.
\]
Use Euclidean length on vectors. The Riesz vector $R$ has principal value kernel $c_dx/|x|^{d+1}$ with $c_d=\Gamma((d+1)/2)/\pi^{(d+1)/2}$.
\begin{theorem}
For either basis, $d\ge1$ and $p=1,2$,
\[
 c\sqrt{\log(d+2)}\le\|R_1\|_{\infty\to\mathrm{BMO}_p}
 \le\|R\|_{\infty\to\mathrm{BMO}_p}\le C\sqrt{\log(d+2)}.
\]
\end{theorem}
It suffices for the upper bound to show
$\|\sum R_j A_j\|_1\lesssim\sqrt{\log(d+2)}$
for vector fields $A$ supported on $B$, with integral zero and $\|A\|_2\le|B|^{-1/2}$. Indeed these are the dual tests for the centered quadratic oscillation and $R_j^*=-R_j$. First test compactly supported inputs, then truncate bounded inputs and subtract constants locally. The kernel differences at infinity converge locally uniformly by derivative decay $O_d(|x|^{-d-1})$. For both bases Plancherel bounds the integral over $(1+1/d)B$ by $(1+1/d)^{d/2}$, since the vector multiplier has length one. We normalize centers to zero. It remains to treat the exterior. Fixed bounded dimensions may be absorbed by classical estimates \cite{S} and a nonconstant smooth test.

\section{Spherical potentials}
Assume $d\ge2$ throughout Sections 2--6. On the unit sphere use probability $\sigma$ and surface area $S_d$. Put $C_d=S_dc_d/(d-1)\asymp d^{-1/2}$ by Stirling. For $0\le\rho<1$ write $D=1-2\rho u\cdot v+\rho^2$. Denote by $T_\rho$ and $P_\rho$ the spherical operators with kernels $D^{-(d-1)/2}$ and $(1-\rho^2)D^{-d/2}$. On harmonics of degree $l$ the second has multiplier $\rho^l$ and the first has multiplier
\[
 \tau_l(\rho)=\rho^l\E[V^l(1-\rho^2 V)^{-1/2}],
 \qquad V\sim\mathrm{Beta}((d-1)/2,1/2).
\]
Indeed insert the beta integral
\[
 D^{-(d-1)/2}=\frac{\int_0^\infty z^{-1/2}(D+z)^{-d/2}\,dz}
 {\mathrm B(1/2,(d-1)/2)}.
\]
Putting $z=(1-v')(1-\rho^2v')/v'$ gives $D+z=D_{\rho v'}/v'$ with $D_\rho=D$. To track the density put $v=v'$ and expand $z=v^{-1}-(1+\rho^2)+\rho^2v$. As $v$ increases from zero to one, $z$ decreases from infinity to zero and $|dz|=(1-\rho^2v^2)v^{-2}\,dv$. Consequently
\[
 \frac{z^{-1/2}|dz|}{(D+z)^{d/2}}
 =\frac{v^{(d-3)/2}(1-v)^{-1/2}}{\sqrt{1-\rho^2v}}\,
 \frac{1-(\rho v)^2}{D_{\rho v}^{d/2}}\,dv .
\]
The last fraction is the Poisson kernel at radius $\rho v$. The other powers of $v$ and $1-v$, after division by the beta integral, form the probability density of $V$. This proves
\begin{equation}\label{mixture}
 T_\rho=\E[(1-\rho^2V)^{-1/2}P_{\rho V}].
\end{equation}

\subsection{The ball upper bound}
For the unit ball of volume $V_d$ write $A(sv)=q_s(v)/V_d$, $d\mu(s)=d\,s^{d-1}ds$ on $(0,1)$. Then $\int\|q_s\|_2^2d\mu\le1$. Decompose $q=bv+W$ with $W$ tangent, and set
\[
 \mathcal D_\rho q=\partial_\rho T_\rho b-\rho^{-1}T_\rho\operatorname{div}_S W.
\]
Differentiating $|x-y|^{1-d}$ in the source variable and integrating by parts on the sphere gives
\[
 \sum R_j A_j(ru)=\frac{c_dr^{-d}}{d-1}\int\mathcal D_{s/r}q_s(u)\,d\mu(s).
\]
The kernel at zero gives $\mathcal D_0q=(d-1)u\cdot\int q\,d\sigma$, whose integral in $s$ vanishes. Thus by Minkowski and $\rho=s/r$ it suffices to prove
\[
 d^{-1/2}\int_0^{d/(d+1)}\|(\mathcal D_\rho-\mathcal D_0)q\|_2\,\frac{d\rho}{\rho}
 \lesssim\sqrt{\log(d+2)}\|q\|_2 .
\]
For an orthonormal basis of spherical harmonics $Y_{lm}$ the gradients $\nabla_SY_{lm}/\sqrt{\Lambda_l}$, $\Lambda_l=l(l+d-2)$, $l\ge1$, are orthonormal by integration by parts. Let $E_l$ be the squared projection norm of $W$ on these gradients at degree $l$. Then
$\|T_\rho\operatorname{div}_S W\|_2^2=\sum_{l\ge1}\Lambda_l\tau_l^2 E_l$ and $\sum E_l\le\|W\|_2^2$.
For $\rho\le1/2$ write $\tau_l=\rho^l m_l$ with $|m_l|\le2$, $|m_l'|\lesssim\rho$ by the beta formula. The degree-one terms after subtracting their limits are $O(\sqrt d\,\rho^2)$, the degree-zero radial derivative is $O(\rho)$ and for $l\ge2$ both coefficients are $O(\sqrt d\,\rho)$ since $\sqrt{\Lambda_l}\le\sqrt d\,l$. This proves the small-radius bound.

For $\rho\ge1/2$, $h=1-\rho$, one has $\tau_l\le h^{-1/2}\rho^l$ and $|\tau_l'|\lesssim h^{-3/2}$ by $l\rho^{l-1}\lesssim1/h$. Integrating the radial bound down to $h=1/(d+1)$ costs $O(\sqrt d)$ before normalization, as does $\mathcal D_0$ by isotropy. For the tangential part Cauchy--Schwarz bounds the normalized integral by
\[
 C\Big(\int_{1/2}^{d/(d+1)}\frac{d\rho}{1-\rho}\Big)^{1/2}
 \Big(\sum_{l\ge1} E_l\frac{\Lambda_l}{d}
 \int_{1/2}^{d/(d+1)}\rho^{2l}\,d\rho\Big)^{1/2}.
\]
The coefficient of $E_l$ is $O((1+l/d)e^{-2l/(d+1)})$. This proves the ball estimate.

\section{A heat estimate at an interval boundary}
Now use $H_t=e^{t\Delta}$. Let $I=[-1,1]$, $w=H_t\ind_I$ in one dimension. We claim
\begin{equation}\label{hardy}
 \int_0^1\int_\R |(H_t(q\ind_I))'|^2/w\,dx\,dt\lesssim\|q\|_{L^2(I)}^2 .
\end{equation}
Within $\sqrt t$ of $I$ one has $w\gtrsim1$ by integrating on an inward interval of length $\sqrt t$. Plancherel bounds the unweighted square integral over all times by $\|q\|_2^2/2$. For $x=1+a$, $a\ge\sqrt t$, write $g(z)=q(1-z)\ind_{[0,2]}(z)$. Integration over $0\le z\le t/a$ and direct differentiation respectively give
\[
 w(1+a)\gtrsim\frac{\sqrt t}a e^{-a^2/(4t)},\qquad
 |(H_t(q\ind_I))'(1+a)|\lesssim at^{-3/2}e^{-a^2/(4t)}
 \int_0^\infty e^{-az/(4t)}|g(z)|\,dz.
\]
Here $z/a\le az/t$ absorbs the derivative factor. Substitute $t=\ell^2$, $a=\ell b$, $z=\ell u$ in the exterior integral to bound it by
\[
 C\int_1^\infty b^3 e^{-b^2/4}\int_0^1
 \Big(\int_0^\infty e^{-bu/4}|g(\ell u)|\,du\Big)^2d\ell\,db .
\]
By Minkowski the inner square root is bounded by $\|g\|_2\int_0^\infty e^{-bu/4}u^{-1/2}du\lesssim b^{-1/2}\|g\|_2$. Reflection handles the other end.

Put $p_t=w/2$, $\kappa_t=-(\log p_t)''$ and let $Y$ be uniform on $I$, $X=Y+\sqrt{2t}Z$ with independent standard normal $Z$. Then
$\kappa_t(x)=1/(2t)-\operatorname{Var}(Y\mid X=x)/(4t^2)\ge0$.
Indeed for the posterior density $\nu$ of mean $m$, we have $\nu'(y)=-(y-x)\nu(y)/(2t)$. Hence
\[
 \operatorname{Var}(Y\mid X=x)=-2t\int_I(y-m)\nu'(y)\,dy
 =2t\big(1-[(y-m)\nu(y)]_{-1}^1\big)\le2t ,
\]
since $-1<m<1$ implies $[(y-m)\nu(y)]_{-1}^1=(1-m)\nu(1)+(1+m)\nu(-1)\ge0$.
For $m_t=\E[q(Y)\mid X=x]$, expanding and integrating the cross term gives
\[
 \int |(p_tm_t)'|^2/p_t=\int p_t|m_t'|^2+\int p_t\kappa_t|m_t|^2.
\]
Thus \eqref{hardy} bounds the time integral of the last term by $C\E|q(Y)|^2$.

\section{The cube upper bound}
Use $Q=I^d$ and now take $Y$ uniform on $Q$ and $Z$ standard Gaussian in $\R^d$. Write $A=q\ind_Q/|Q|$, $w_t=\prod_j p_t(x_j)$ and $H_t A=w_t m$, where $m=\E[q(Y)\mid X=x]$. Two integrations by parts give
\begin{equation}\label{divergence}
 \int\frac{|\operatorname{div}(w_t m)|^2}{w_t}
 =\sum_{i,j}\int w_t\,\partial_jm_i\overline{\partial_i m_j}
 +\sum_j\int w_t\,\kappa_t(x_j)|m_j|^2 .
\end{equation}
For fixed $t>0$ write $\langle\cdot,\cdot\rangle_t$ for the $L^2(w_t\,dx)$ inner product and $L_j=-\partial_j-\partial_j\log w_t$ for the adjoint of $\partial_j$. Then $w_t^{-1}\operatorname{div}(w_tm)=-\sum_jL_jm_j$. Commuting one derivative through the adjoint gives
\[
 \partial_j L_i h=L_i\partial_jh-(\partial_j\partial_i\log w_t)h
 = L_i\partial_jh+\mathbf{1}_{i=j}\kappa_t(x_j)h .
\]
Indeed $\log w_t$ is the sum of one-variable functions. Thus
\[
 \langle L_i m_i,L_jm_j\rangle_t
 =\langle\partial_jm_i,\partial_i m_j\rangle_t
 +\mathbf{1}_{i=j}\langle\kappa_t(x_j)m_j,m_j\rangle_t.
\]
Summation proves the identity. The first sum in \eqref{divergence} is bounded by $\int w_t\|\nabla m\|_{\rm HS}^2$. Since $w_t$ and $w_t m$ solve the heat equation,
$\frac d{dt}\int w_t|m|^2=-2\int w_t\|\nabla m\|_{\rm HS}^2$
as follows. Subtract $m\partial_t w_t$ from $\partial_t(w_tm)$ and use the two heat equations to obtain
$w_t\partial_t m=w_t\Delta m+2\nabla w_t\cdot\nabla m$ componentwise. Hence
\[
 \partial_t(w_t|m|^2)=\Delta(w_t|m|^2)-2w_t\|\nabla m\|_{\rm HS}^2.
\]
The Laplacian integrates to zero. Jensen bounds the initial energy by $\E|q|^2$. For the second sum the conditional law is a product, so
\[
 |m_j(X)|^2\le\E\big[|\E(q_j(Y)\mid X_j,Y_{-j})|^2\mid X\big].
\]
Multiply by $\kappa_t(X_j)$ and apply the interval estimate on each fiber with $Y_{-j}$ fixed. Summing yields
\[
 \int_0^1\int\frac{|\operatorname{div}H_tA|^2}{w_t}\,dx\,dt
 \lesssim\sum_j\E|q_j(Y)|^2\le1
\]
up to an absolute constant. All integrations by parts first hold for bounded inputs at positive times by Gaussian tails and bounded conditional moments of $Y$. Approximation and Fatou extend the result to $L^2$ data.

Up to sign, the Riesz divergence is $\pi^{-1/2}\int_0^\infty t^{-1/2}\operatorname{div}H_t A\,dt$ by Fourier transform, with truncated integrals converging in $L^2$. On $[d^{-3},1]$ use Cauchy--Schwarz in space against the probability density $w_t$, then in time, at cost $O(\sqrt{3\log d})$. For $t<d^{-3}$ and $x\notin(1+1/d)Q$, a displacement from $Q$ has some coordinate larger than $1/d$ in modulus. The directional Gaussian derivative has second moment $1/(2t)$ in any unit direction. Cauchy--Schwarz and the Gaussian union bound therefore give exterior $L^1$ norm for the divergence at most
$Ct^{-1/2}\sqrt d\,e^{-c/(d^2t)}\|A\|_1$. Including the representation weight $t^{-1/2}$ and setting $u=c/(d^2t)$, the contribution is bounded by
\[
 C\sqrt d\int_0^{d^{-3}}e^{-c/(d^2t)}\,\frac{dt}{t}
 =C\sqrt d\int_{cd}^\infty e^{-u}\frac{du}{u}
 \le C'd^{-1/2}e^{-cd}.
\]

For $t\ge1$, $\|H_t A\|_1\lesssim t^{-1/2}$. Indeed test against $|g|\le1$, subtract the cube mean of $H_tg$ and use the tensorized interval Poincar\'e inequality. The squared Hilbert--Schmidt norm of $\nabla H_tg$ is at most $1/(2t)$ by Bessel's inequality for the orthonormal scores $Z_j$ in $\partial_j H_tg=(2t)^{-1/2}\E[Z_jg(x+\sqrt{2t}Z)]$. Factoring at $t/2$ and using $\|\operatorname{div}H_{t/2}b\|_1\lesssim t^{-1/2}\|b\|_1$ by the same directional derivative estimate yields an integrable $O(t^{-3/2})$ after weighting. This proves the cube bound.

\section{Exterior shells and their angular response}
We construct real scalar tests for both lower bounds. Use radial unit $r_0=1$ for the ball and $r_0=\sqrt{d/3}$ for the cube. Take $\lambda_k=8^k$ for the ball and $\pi8^k$ for the cube, $k\ge1$, $\lambda_k\le d^{1/8}$. There are $K\asymp\log d$ terms for large $d$. With $\delta=10^{-3}$ put
\[
 I_k=[1+\delta/\lambda_k^2,1+2\delta/\lambda_k^2],\qquad
 f(r_0ru)=\sum_k\ind_{I_k}(r)\cos(\lambda_k\sqrt d\,u_1).
\]
Disjointness gives $\|f\|_\infty\le1$. By oddness $R_1f$ has zero mean on both symmetric test sets. Write $f_k(u)=\cos(\lambda_k\sqrt d\,u_1)$.
For $y=r_0sv$ with $|s-1|\le C_0/\sqrt d$ the shells are separated from $y$ for large $d$. Differentiation of the potential gives, with $\rho=s/r$,
\[
 R_1f(y)=-C_d\sum_k\int_{I_k}
 \left[\frac{v_1}{r}\partial_\rho T_\rho f_k(v)
 +\frac1s e_1\cdot\nabla_S T_\rho f_k(v)\right]dr.
\]
Here $h=1-\rho\asymp\delta/\lambda_k^2$ uniformly.

We need a pointwise derivative bound. For $t=u\cdot v$ the Poisson law has $\E t=\rho$, $\E(t-\rho)^2=(1-\rho^2)/d$ by the first two harmonics. Differentiating $\int D^{-d/2}d\sigma=(1-\rho^2)^{-1}$ gives
$\E_{P_\rho}D^{-1}=(1-\rho^2)^{-1}+4\rho^2/[d(1-\rho^2)^2]$.
Consequently for $h\ge1/d$,
\[
 \|\partial_\rho T_\rho\|_{\infty\to\infty}
 \le\frac{d-1}{1-\rho^2}\E_{P_\rho}|t-\rho|D^{-1/2}\lesssim\sqrt d/h .
\]
On $|z|=|\sqrt d\,v_1|\le\pi$ the radial term therefore costs $O(K/\sqrt d)$.

Use the beta mixture \eqref{mixture} with $w=(1-\rho^2 V)^{-1/2}$, $A_\rho=\E w\asymp\lambda_k$ by Jensen and $\E V=1-1/d$. Conditionally on $V$ take the Poisson law of parameter $\rho V$ about $v$. Given $t=u\cdot v$,
\[
 \sqrt d\,u_1=tz+\sqrt{1-t^2}\sqrt{1-z^2/d}\,W,
\]
where $W$ is independent, symmetric, with variance $d/(d-1)$ by rotational invariance in the transverse sphere. Normalized weighting by $w$ decreases $\E(1-V)$ by monotonicity, so $\E_w(1-t)\le h+1/d$ and $\E_w(1-t^2)\le2(h+1/d)$. For $\lambda=\lambda_k$ set
\[
 B_{\lambda,\rho}=\E[w t\cos(\lambda\sqrt{1-t^2}W)].
\]
Using $|t|\le1$ and $1-\cos x\le x^2/2$ gives
$B_{\lambda,\rho}/A_\rho\ge1-(1+2\lambda^2)(h+1/d)\ge3/4$ for large $d$.
Differentiate the conditional formula in $z$. Replacing $tz$ by $z$ and $\sqrt{1-z^2/d}$ by one in the sine costs $O(\lambda(h+1/d)+\lambda/d)$ after normalization, by the first moment bounds. Differentiating the square root costs $O(1/d)$. Symmetry gives
\[
 \partial_z T_\rho f_k=-\lambda B_{\lambda,\rho}\sin(\lambda z)
 +O(\lambda A_\rho(\lambda^{-1}+\lambda/d)).
\]
As $e_1\cdot\nabla_S=\sqrt d(1-z^2/d)\partial_z$ on zonal functions and the normalized errors sum to $O(1)$, we obtain
\begin{equation}\label{response}
 R_1 f(y)=(1-z^2/d)\sum_k a_k(s)\sin(\lambda_k z)+O(1),\quad
 a_k(s)=\frac{C_d\sqrt d\,\lambda_k}s\int_{I_k}B_{\lambda_k,s/r}\,dr\asymp1.
\end{equation}

\section{Averaging in the two bases}
For coefficients comparable to one the sum of $K$ sines at frequencies $8^k$ has normalized $L^1[-\pi,\pi]$ norm $\gtrsim\sqrt K$. Orthogonality gives squared norm comparable to $K$ and the fourth moment is $O(K^2)$ since four signed powers summing to zero must cancel in pairs by dominance of the largest power. For the sum $S$, H\"older with exponents $3/2$ and $3$ gives
$\|S\|_2^2\le\|S\|_1^{2/3}\|S\|_4^{4/3}$.
Thus $\|S\|_1\ge\|S\|_2^3/\|S\|_4^2\gtrsim\sqrt K$, as needed in \eqref{response}. On the sphere the density of $z$ is proportional to $(1-z^2/d)^{(d-3)/2}$ and bounded below on this interval by the beta integral. Integrating on $1-1/d\le s\le1$, of ball probability at least $1-e^{-1}$, proves the ball lower bound.

For the cube fix $y'=(y_2,\ldots,y_d)$ and put $s_0=|y'|/r_0$. The transverse radius satisfies
\[
 s_0^2=\frac3d\sum_{i=2}^d y_i^2,\qquad
 \E s_0^2=1-\frac1d,\qquad
 \operatorname{Var}(s_0^2)=\frac{9(d-1)}{d^2}\left(\frac15-\frac19\right).
\]
Using $|s_0-1|\le |s_0^2-1|$ and Chebyshev's inequality, choose $C_0$ so that $|s_0-1|\le C_0/(2\sqrt d)$ on a set of transverse probability at least $3/4$. Fix such a transverse point. Since $s_0\ge1/2$ for large $d$, uniformly for $|y_1|\le1$ we have
\[
 s-s_0=\frac{3y_1^2}{d(s+s_0)}=O(d^{-1}),\qquad
 z-z_0=\sqrt3 y_1\frac{s_0-s}{ss_0}=O(d^{-1}),
 \quad z_0=\frac{\sqrt3 y_1}{s_0}.
\]
Thus both radii lie in the range of the response formula. It remains to freeze the coefficients at the transverse radius before applying orthogonality.

The coefficient $B_{\lambda,\rho}$ is $T_\rho$ applied at the pole to the fixed bounded function $t\E_W\cos(\lambda\sqrt{1-t^2}W)$. The pointwise derivative bound therefore gives $|a_k'(s)|\lesssim1+\sqrt d\,\lambda_k$. Replacing $s,z$ in the sum by $s_0,z_0$ costs at most $C\sum_k(\lambda_k/\sqrt d+1/d)=O(1)$. Now the coefficients are independent of $y_1$ and $z_0$ has density bounded below on $[-1,1]$. More precisely the conditional density is $s_0/(2\sqrt3)$ on $[-\sqrt3/s_0,\sqrt3/s_0]$, an interval containing $[-1,1]$. On the latter interval $1-z^2/d\ge1/2$ for large $d$. Hence
\[
 \E_{y_1}|R_1 f(y)|\ge c\int_{-1}^1
 \left|\sum_k a_k(s_0)\sin(\pi8^k v)\right|\,dv-C
 \ge c'\sqrt K-C.
\]
The final inequality uses the change of variable $\pi v\in[-\pi,\pi]$. Averaging over the good $y'$ proves the cube lower bound.\qed

\Needspace{23\baselineskip}
\section*{Lean formalization}
Lean 4 source files associated with this paper are available in the
\href{https://github.com/alizeisnotalice/PTZ-Lean/tree/main/Papers/riesz-transforms-in-ball-and-cube-bmo}{PTZ Lean repository}. The files include auxiliary results and results stated under explicit hypotheses. Their coverage of the theorems in this paper has not been independently verified, and a complete formal verification of the paper is not claimed.

\section*{Declaration of AI use}
The authors used OpenAI Codex for mathematical reasoning, proof development, literature searches, drafting, revision and \LaTeX{} typesetting. In particular, Codex assisted with the beta integral for the spherical kernel and the weighted divergence identity. The authors take full responsibility for the content of this paper.

\end{document}